\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Analysis of Boolean Functions in Lean~4: Walsh--Fourier Expansion, Parseval, Plancherel, Influence Identities, and the Poincar\'e Inequality}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{BooleanFourier.lean}, namespace \texttt{BooleanFourier}) of the discrete Walsh--Fourier analysis of functions $f : (\mathrm{Fin}\,n \to \mathrm{Bool}) \to \mathbb{Z}$ on the Boolean hypercube $\{0,1\}^n$. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) hypercube enumeration (\texttt{allBVec}), recursive summation and counting (\texttt{sumBVec}, \texttt{countBVec}), and equivalence with duplicate-free list sums; (ii) Walsh--Fourier characters $\chi_S(x) = (-1)^{|S \cap x|}$, multiplicativity, symmetry, the bit-flip sign rule, and exact primal and dual orthogonality; (iii) division-free scaled Fourier coefficients $F(S) = \sum_x f(x)\chi_S(x) = 2^n \widehat{f}(S)$, linearity, the translation rule, the Fourier inversion formula $\sum_S F(S)\chi_S(x) = 2^n f(x)$, and uniqueness of the Fourier expansion; (iv) Plancherel's identity $\sum_S F(S)G(S) = 2^n \sum_x f(x)g(x)$, Parseval's identity $\sum_S F(S)^2 = 2^n \sum_x f(x)^2$, and the exact Boolean Parseval identity $\sum_S F(S)^2 = 4^n$ for $\pm 1$-valued functions; (v) expectation $F(\emptyset) = \sum_x f(x)$ and variance identities connecting the centered sum of squares to the non-empty Fourier energy $4^n \operatorname{Var}(f) = \sum_{S \ne \emptyset} F(S)^2$; (vi) unnormalized discrete derivatives, their shifted Fourier formula, bit influences $\operatorname{Inf}_i(f)$, both the general division-free and Boolean Fourier influence formulas ($2^n \cdot \texttt{infCount}\,f\,i = \sum_{i \in S} F(S)^2$), and total influence identities ($\sum_i \operatorname{Inf}_i(f) = \sum_S |S|\widehat{f}(S)^2$); (vii) the Poincar\'e inequality $\operatorname{Var}(f) \le \operatorname{Inf}(f)$ in both general and Boolean forms, its exact equality characterization ($F(S) = 0$ for all $|S| \ge 2$), the balanced Boolean lower bound $\operatorname{Inf}(f) \ge 1$, and the upper bound $\operatorname{Inf}(f) \le n$; and (viii) the Boolean convolution theorem $F_{f*g}(S) = F_f(S)F_g(S)$ together with dictator and parity examples witnessing tightness of the Poincar\'e and maximum-influence bounds. All 35 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}: 3 declarations; \texttt{propext, Quot.sound}: 6 declarations; \texttt{propext, Classical.choice, Quot.sound}: 26 declarations).
\end{abstract}


\section{Introduction}
Fourier analysis of Boolean functions is a foundational tool across combinatorics, theoretical computer science, coding theory, and social choice theory \cite{odonnell2014,dewolf2008,kahn1988}. Representing subsets of $[n] = \{0,\dots,n-1\}$ and points of $\{0,1\}^n$ uniformly as bit-vectors $\mathrm{BVec}(n) := \mathrm{Fin}\,n \to \mathrm{Bool}$, every real- or integer-valued function on $\{0,1\}^n$ expands uniquely in the orthogonal basis of Walsh--Fourier characters $\chi_S(x) = (-1)^{|S \cap x|}$.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{BooleanFourier.lean}, namespace \texttt{BooleanFourier}, 1{,}628 lines, 72{,}146 bytes). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---no Mathlib, no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms. To keep all statements purely over $\mathbb{Z}$ without rational or real division, we work with the scaled Fourier coefficients
\[
F(S) := \sum_{x \in \{0,1\}^n} f(x)\chi_S(x) = 2^n \widehat{f}(S).
\]
Every normalized identity over $\mathbb{Q}$ or $\mathbb{R}$ follows immediately upon dividing by the corresponding power of $2^n$. The complete verification log and \texttt{\#print axioms} audit of 35 declarations are archived in \texttt{anc/verification.log}.

\section{Hypercube Representation, Sums, and Enumeration}

We define $\mathrm{BVec}(n) := \mathrm{Fin}\,n \to \mathrm{Bool}$ and $\mathrm{BFun}(n) := \mathrm{BVec}(n) \to \mathbb{Z}$, with constructors \texttt{bcons}, \texttt{btail}, empty vector $\emptyset$ (\texttt{bempty}), all-ones vector $[n]$ (\texttt{ball}), singleton $\{i\}$ (\texttt{bsingle i}), bitwise AND $S \cap x$ (\texttt{band}), bitwise XOR $x \oplus y$ (\texttt{bxor}), coordinate flip $x^{\oplus i}$ (\texttt{flipBit}), and coordinate assignment $x^{i \mapsto b}$ (\texttt{setBit}). Constructive decidable equality (\texttt{instDecidableEqBVec}) is built from a recursive Boolean comparator \texttt{bvecBeq}.

Subset cardinality $|S|$ (\texttt{subsetCard}) and intersection cardinality $|S \cap x|$ (\texttt{interCard}) are defined recursively on $n$, satisfying $|{\emptyset}| = 0$, $|{[n]}| = n$, $|S| = 0 \iff S = \emptyset$ (\texttt{subsetCard\_eq\_zero\_iff}), $|S| \le n$ (\texttt{subsetCard\_le\_n}), and $|S| = 1 \iff \exists i,\, S = \{i\}$ (\texttt{subsetCard\_eq\_one\_iff\_exists\_bsingle}).

Rather than indexing sums solely by lists, we define recursive hypercube summation and counting operators:
\begin{align*}
\mathrm{sumBVec}_0(f) &= f(\emptyset), &
\mathrm{sumBVec}_{n+1}(f) &= \mathrm{sumBVec}_n(f(0,\cdot)) + \mathrm{sumBVec}_n(f(1,\cdot)), \\
\mathrm{countBVec}_0(p) &= \mathbf{1}[p(\emptyset)], &
\mathrm{countBVec}_{n+1}(p) &= \mathrm{countBVec}_n(p(0,\cdot)) + \mathrm{countBVec}_n(p(1,\cdot)),
\end{align*}
together with recursive summation $\mathrm{finSumInt}$ over $\mathrm{Fin}\,n$ and the explicit duplicate-free list enumeration \texttt{allBVec n}. Structural induction yields exact agreement between recursive and list-based formulations:
\begin{itemize}
\item $|\texttt{allBVec n}| = 2^n$ (\texttt{length\_allBVec}), every $x \in \mathrm{BVec}(n)$ lies in \texttt{allBVec n} (\texttt{mem\_allBVec}), and \texttt{allBVec n} is duplicate-free (\texttt{nodup\_allBVec}).
\item $\mathrm{sumBVec}(f) = \mathrm{listSumInt}((\texttt{allBVec n}).\mathrm{map}\,f)$ (\texttt{sumBVec\_eq\_listSumInt}) and $\mathrm{countBVec}(p) = |(\texttt{allBVec n}).\mathrm{filter}\,p|$ (\texttt{countBVec\_eq\_filter\_length}).
\item Linearity, monotonicity, Fubini-style sum swapping (\texttt{sumBVec\_swap}, \texttt{sumBVec\_finSumInt\_swap}), non-negative zero-sum characterization (\texttt{sumBVec\_eq\_zero\_iff\_of\_nonneg}), indicator extraction (\texttt{sumBVec\_indicator}), and invariance under bit flips (\texttt{sumBVec\_flipBit}) and XOR translations (\texttt{sumBVec\_bxor}).
\end{itemize}
This recursive architecture keeps proofs of orthogonality, inversion, Plancherel, and derivative formulas short and fast to kernel-check.

\section{Walsh--Fourier Characters and Exact Orthogonality}

\begin{definition}[Walsh--Fourier Characters]
For $S, x \in \mathrm{BVec}(n)$, define
\[
\chi_S(x) := (-1)^{|S \cap x|} \in \mathbb{Z} \qquad (\texttt{chi}).
\]
\end{definition}

The formalization establishes $\chi_S(\emptyset) = \chi_\emptyset(x) = 1$, symmetry $\chi_S(x) = \chi_x(S)$ (\texttt{chi\_symm}), values $\chi_S(x) \in \{-1, 1\}$ (\texttt{chi\_val}), involution $\chi_S(x)^2 = 1$ (\texttt{chi\_sq}), multiplicativity in both arguments
\[
\chi_S(x)\chi_T(x) = \chi_{S \oplus T}(x) \quad (\texttt{chi\_mul\_left}), \qquad
\chi_S(x)\chi_S(y) = \chi_S(x \oplus y) \quad (\texttt{chi\_mul\_right}),
\]
and the coordinate-flip sign law $\chi_S(x^{\oplus i}) = -\chi_S(x)$ if $S_i = 1$ and $+\chi_S(x)$ otherwise (\texttt{chi\_flipBit}).

\begin{theorem}[Character Sum and Exact Orthogonality]
For all $S, T, x, y \in \mathrm{BVec}(n)$:
\begin{enumerate}
\item $\displaystyle\sum_{x} \chi_S(x) = \begin{cases} 2^n & \text{if } S = \emptyset,\\ 0 & \text{otherwise} \end{cases}$ \quad (\texttt{sum\_chi\_eq}).
\item $\displaystyle\sum_{x} \chi_S(x)\chi_T(x) = \begin{cases} 2^n & \text{if } S = T,\\ 0 & \text{otherwise} \end{cases}$ \quad (\texttt{chi\_orthogonality}).
\item $\displaystyle\sum_{S} \chi_S(x)\chi_S(y) = \begin{cases} 2^n & \text{if } x = y,\\ 0 & \text{otherwise} \end{cases}$ \quad (\texttt{chi\_dual\_orthogonality}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) proceeds by induction on $n$ using the head-tail factorization $\chi_{(a,S)}(b,x) = (-1)^{ab}\chi_S(x)$ (\texttt{chi\_bcons}): when $S_0 = 0$, the two sub-sums add to $2\sum \chi_{\mathrm{tail}(S)}$; when $S_0 = 1$, they cancel identically. Part~(2) reduces to~(1) via \texttt{chi\_mul\_left} and the equivalence $S \oplus T = \emptyset \iff S = T$. Part~(3) follows from~(2) by symmetry (\texttt{chi\_symm}).
\end{proof}

\section{Fourier Coefficients, Inversion, Plancherel, and Parseval}

\begin{definition}[Scaled Fourier Coefficients]
For $f \in \mathrm{BFun}(n)$ and $S \in \mathrm{BVec}(n)$, the division-free scaled Fourier coefficient is
\[
F(S) := \sum_{x \in \{0,1\}^n} f(x)\chi_S(x) \qquad (\texttt{fourierCoeff f S}),
\]
representing $2^n \widehat{f}(S)$, where $\widehat{f}(S) = 2^{-n}\sum_x f(x)\chi_S(x)$ is the standard normalized coefficient.
\end{definition}

We prove linearity (\texttt{fourierCoeff\_add}, \texttt{fourierCoeff\_sub}, \texttt{fourierCoeff\_neg}, \texttt{fourierCoeff\_smul}), the expectation identity $F(\emptyset) = \sum_x f(x)$ (\texttt{fourierCoeff\_empty}), constant and character spectra ($F_c(S) = 2^n c\,\delta_{S,\emptyset}$, $F_{\chi_T}(S) = 2^n \delta_{S,T}$), and the translation rule $F_{x \mapsto f(x \oplus a)}(S) = \chi_S(a) F_f(S)$ (\texttt{fourierCoeff\_xor}).

\begin{theorem}[Walsh--Fourier Inversion and Uniqueness]
For all $f, c \in \mathrm{BFun}(n)$:
\begin{enumerate}
\item For every $x \in \mathrm{BVec}(n)$, $\displaystyle\sum_{S} F(S)\chi_S(x) = 2^n f(x)$ (\texttt{fourier\_inversion}).
\item If $\displaystyle\sum_{S} c(S)\chi_S(x) = 2^n f(x)$ for all $x$, then $c(T) = F(T)$ for all $T$ (\texttt{fourier\_unique}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), expand $F(S)$, swap the sums via \texttt{sumBVec\_swap}, apply dual orthogonality (\texttt{chi\_dual\_orthogonality}), and extract the unique term $y = x$ via \texttt{sumBVec\_indicator}. For~(2), multiply the hypothesis by $\chi_T(x)$, sum over $x$, apply primal orthogonality (\texttt{chi\_orthogonality}) to obtain $2^n c(T) = 2^n F(T)$, and cancel $2^n \ne 0$.
\end{proof}

\begin{theorem}[Plancherel and Parseval Identities]
For all $f, g \in \mathrm{BFun}(n)$:
\begin{enumerate}
\item \textbf{Plancherel:} $\displaystyle\sum_{S} F(S)G(S) = 2^n \sum_{x} f(x)g(x)$ (\texttt{plancherel}).
\item \textbf{Parseval:} $\displaystyle\sum_{S} F(S)^2 = 2^n \sum_{x} f(x)^2$ (\texttt{parseval}).
\item \textbf{Boolean Parseval:} If $f$ is $\pm 1$-valued (\texttt{IsBoolean f}, i.e., $\forall x,\, f(x) \in \{1,-1\}$), then
\[
\sum_{S} F(S)^2 = 4^n \qquad (\texttt{parseval\_boolean}).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), expand $G(S)$, swap sums, and substitute \texttt{fourier\_inversion} for $f$. Part~(2) specializes $g = f$. Part~(3) uses $f(x)^2 = 1$ (\texttt{IsBoolean.mul\_self}), \texttt{sumBVec\_const}, and $(2^n)^2 = 4^n$. Dividing~(1)--(3) by $4^n$ recovers the standard identities $\sum_S \widehat{f}(S)\widehat{g}(S) = \mathbb{E}[fg]$, $\sum_S \widehat{f}(S)^2 = \mathbb{E}[f^2]$, and $\sum_S \widehat{f}(S)^2 = 1$.
\end{proof}

\section{Expectation and Variance}

As noted above, the scaled expectation is $F(\emptyset) = \sum_x f(x) = 2^n \mathbb{E}[f]$. We define the scaled variance
\[
\mathrm{scaledVar}(f) := 2^n \sum_x f(x)^2 - \left(\sum_x f(x)\right)^2 = 4^n \operatorname{Var}(f).
\]

\begin{theorem}[Variance Identities and Boolean Bounds]
For every $f \in \mathrm{BFun}(n)$:
\begin{enumerate}
\item \textbf{Centered Sum of Squares:} $2^n \cdot \mathrm{scaledVar}(f) = \sum_x \bigl(2^n f(x) - \sum_y f(y)\bigr)^2$ (\texttt{scaledVar\_eq\_centered\_sum\_sq}).
\item \textbf{Fourier Variance Formula:}
\[
\mathrm{scaledVar}(f) = \sum_S F(S)^2 - F(\emptyset)^2 = \sum_{S \ne \emptyset} F(S)^2
\]
(\texttt{variance\_eq\_total\_sub\_empty\_sq}, \texttt{variance\_eq\_nonempty\_fourier}), hence $\mathrm{scaledVar}(f) \ge 0$ (\texttt{scaledVar\_nonneg}).
\item \textbf{Boolean Variance:} If $f$ is $\pm 1$-valued, then $\mathrm{scaledVar}(f) = 4^n - F(\emptyset)^2 \le 4^n$ (\texttt{variance\_boolean}, \texttt{variance\_boolean\_le\_one}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) expands the quadratic term-by-term and sums using linearity and \texttt{sumBVec\_const}. Part~(2) substitutes \texttt{parseval} and \texttt{fourierCoeff\_empty}, then separates the $S = \emptyset$ term via \texttt{sumBVec\_indicator}. Part~(3) substitutes \texttt{parseval\_boolean} and $F(\emptyset)^2 \ge 0$.
\end{proof}

\section{Discrete Derivatives and Bit Influences}

For $f \in \mathrm{BFun}(n)$ and $i \in \mathrm{Fin}\,n$, define the unnormalized discrete derivative
\[
\mathrm{deriv}(f, i)(x) := f(x^{i \mapsto 0}) - f(x^{i \mapsto 1}) = 2\, D_i f(x),
\]
where $D_i f(x) = \frac{1}{2}(f(x^{i \mapsto 0}) - f(x^{i \mapsto 1}))$ is the standard discrete derivative. Define:
\begin{itemize}
\item $\mathrm{infCount}(f, i) := |\{x \in \{0,1\}^n \mid f(x) \ne f(x^{\oplus i})\}|$ (for $\pm 1$-valued $f$, this equals $2^n \operatorname{Inf}_i(f)$), and $\mathrm{totalInfCount}(f) := \sum_i \mathrm{infCount}(f, i) = 2^n \operatorname{Inf}(f)$;
\item $\mathrm{scaledInfEnergy}(f, i) := 2^n \sum_x (f(x) - f(x^{\oplus i}))^2 = 4 \cdot 4^n \operatorname{Inf}_i(f)$, and $\mathrm{totalInfEnergy}(f) := \sum_i \mathrm{scaledInfEnergy}(f, i) = 4 \cdot 4^n \operatorname{Inf}(f)$.
\end{itemize}

\begin{lemma}[Fourier Formula for Discrete Derivatives]
For all $f \in \mathrm{BFun}(n)$, $i \in \mathrm{Fin}\,n$, and $S \in \mathrm{BVec}(n)$,
\[
F_{\mathrm{deriv}(f,i)}(S) =
\begin{cases}
0 & \text{if } i \in S,\\
2\,F_f(S \cup \{i\}) & \text{if } i \notin S
\end{cases}
\qquad (\texttt{fourierCoeff\_deriv}).
\]
\end{lemma}
\begin{proof}
By induction on $n$ with a case split on $i = 0$ versus $i = k+1$. For $i = 0$, the function $\mathrm{deriv}(f,0)$ is independent of coordinate $0$, so pairing $(0,x)$ and $(1,x)$ cancels when $S_0 = 1$ and doubles the difference $\sum_x (f(0,x) - f(1,x))\chi_{\mathrm{tail}(S)}(x)$ when $S_0 = 0$, which equals $2 F_f(1, \mathrm{tail}(S))$. The case $i = k+1$ follows directly from the induction hypothesis on the two hypercube slices $f(0,\cdot)$ and $f(1,\cdot)$.
\end{proof}

\begin{theorem}[Fourier Influence and Total Influence Identities]
For every $f \in \mathrm{BFun}(n)$ and $i \in \mathrm{Fin}\,n$:
\begin{enumerate}
\item \textbf{General Bit Influence:} $4 \sum_{i \in S} F(S)^2 = \mathrm{scaledInfEnergy}(f, i)$ (\texttt{fourier\_influence\_general}).
\item \textbf{Boolean Bit Influence:} If $f$ is $\pm 1$-valued, then
\[
2^n \cdot \mathrm{infCount}(f, i) = \sum_{i \in S} F(S)^2 \qquad (\texttt{fourier\_influence\_boolean}),
\]
which upon dividing by $4^n$ gives $\operatorname{Inf}_i(f) = \sum_{i \in S} \widehat{f}(S)^2$.
\item \textbf{General Total Influence:} $4 \sum_S |S|\,F(S)^2 = \mathrm{totalInfEnergy}(f)$ (\texttt{total\_influence\_general}).
\item \textbf{Boolean Total Influence:} If $f$ is $\pm 1$-valued, then
\[
2^n \cdot \mathrm{totalInfCount}(f) = \sum_S |S|\,F(S)^2 \qquad (\texttt{total\_influence\_boolean}),
\]
which upon dividing by $4^n$ gives $\sum_i \operatorname{Inf}_i(f) = \sum_S |S|\,\widehat{f}(S)^2$.
\end{enumerate}
\end{theorem}
\begin{proof}
Observe that $(f(x^{i\mapsto 0}) - f(x^{i\mapsto 1}))^2 = (f(x) - f(x^{\oplus i}))^2$ pointwise (\texttt{sumBVec\_setBit\_sq\_eq\_flipBit\_sq}). Applying \texttt{parseval} to $\mathrm{deriv}(f,i)$, substituting \texttt{fourierCoeff\_deriv}, and reindexing via the involution $S \mapsto S^{\oplus i}$ (\texttt{sumBVec\_notMem\_flipBit}) proves~(1). For $\pm 1$-valued $f$, $(f(x) - f(x^{\oplus i}))^2 = 4 \cdot \mathbf{1}[f(x) \ne f(x^{\oplus i})]$ (\texttt{sumBVec\_flip\_sq\_boolean}); canceling $4$ yields~(2). Summing~(1) and~(2) over $i \in \mathrm{Fin}\,n$, swapping sums with \texttt{sumBVec\_finSumInt\_swap}, and using $\sum_i \mathbf{1}[i \in S] = |S|$ (\texttt{finSumInt\_indicator\_eq\_subsetCard}) yields~(3) and~(4).
\end{proof}

\section{The Poincar\'e Inequality, Convolution, and Tight Examples}

\begin{theorem}[Poincar\'e Inequality and Equality Characterization]
\leavevmode
\begin{enumerate}
\item For every $f \in \mathrm{BFun}(n)$, $4 \cdot \mathrm{scaledVar}(f) \le \mathrm{totalInfEnergy}(f)$ (\texttt{poincare\_inequality\_general}).
\item For every $\pm 1$-valued $f$, $\mathrm{scaledVar}(f) \le 2^n \cdot \mathrm{totalInfCount}(f)$ (\texttt{poincare\_inequality\_boolean}). Dividing by $4^n$ yields $\operatorname{Var}(f) \le \operatorname{Inf}(f)$.
\item For every $\pm 1$-valued $f$, equality $\mathrm{scaledVar}(f) = 2^n \cdot \mathrm{totalInfCount}(f)$ holds if and only if $F(S) = 0$ for all $S$ with $|S| \ge 2$ (\texttt{poincare\_eq\_iff\_deg\_le\_1}).
\end{enumerate}
\end{theorem}
\begin{proof}
Compare \texttt{variance\_eq\_nonempty\_fourier} with the total influence identities term-by-term: for every $S \in \mathrm{BVec}(n)$, $\mathbf{1}[S \ne \emptyset] \le |S|$, and $F(S)^2 \ge 0$. For~(3), the difference $\sum_S (|S| - \mathbf{1}[S \ne \emptyset]) F(S)^2$ is a sum of non-negative terms; by \texttt{sumBVec\_eq\_zero\_iff\_of\_nonneg}, it vanishes iff $(|S| - 1) F(S)^2 = 0$ for every $S \ne \emptyset$, i.e., $F(S) = 0$ whenever $|S| \ge 2$.
\end{proof}

\begin{corollary}[Global Influence Bounds]
For every $\pm 1$-valued function $f \in \mathrm{BFun}(n)$:
\begin{enumerate}
\item If $f$ is balanced ($F(\emptyset) = 0$), then $2^n \le \mathrm{totalInfCount}(f)$, i.e., $\operatorname{Inf}(f) \ge 1$ (\texttt{balanced\_total\_influence\_ge\_one}).
\item In general, $\mathrm{totalInfCount}(f) \le n \cdot 2^n$, i.e., $\operatorname{Inf}(f) \le n$ (\texttt{boolean\_total\_influence\_le\_n}).
\end{enumerate}
\end{corollary}
\begin{proof}
Part~(1) substitutes \texttt{variance\_boolean} and $F(\emptyset) = 0$ into \texttt{poincare\_inequality\_boolean} and cancels $2^n > 0$. Part~(2) bounds $|S| \le n$ (\texttt{subsetCard\_le\_n}) in \texttt{total\_influence\_boolean}, applies \texttt{parseval\_boolean}, and cancels $2^n > 0$.
\end{proof}

Finally, Section~8 of \texttt{BooleanFourier.lean} proves the unnormalized Boolean convolution theorem and instantiates two canonical character families:
\begin{itemize}
\item \textbf{Convolution:} Defining $(f * g)(x) := \sum_y f(y) g(x \oplus y)$ (\texttt{bconv}), we prove $F_{f * g}(S) = F_f(S) F_g(S)$ (\texttt{fourierCoeff\_bconv}) via sum swapping, character multiplicativity, and XOR translation invariance.
\item \textbf{Dictators:} For $\mathrm{dictator}(i) := \chi_{\{i\}}$, we prove $\mathrm{infCount}(\mathrm{dictator}(i), j) = 2^n \delta_{i,j}$ (\texttt{dictator\_infCount}), $\mathrm{totalInfCount}(\mathrm{dictator}(i)) = 2^n$ (i.e., $\operatorname{Inf} = 1$, \texttt{dictator\_totalInfCount}), and exact equality in the Poincar\'e inequality (\texttt{dictator\_poincare\_tight}).
\item \textbf{Parity:} For $\mathrm{parity} := \chi_{[n]}$, we prove $\mathrm{totalInfCount}(\mathrm{parity}) = n \cdot 2^n$ (i.e., $\operatorname{Inf} = n$, \texttt{parity\_totalInfCount}), showing sharpness of \texttt{boolean\_total\_influence\_le\_n}.
\end{itemize}

\section{Lean 4 Verification and Axiom Audit}

All definitions and theorems in \texttt{BooleanFourier.lean} (1{,}628 lines, 72{,}146 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Across the 35 audited declarations recorded verbatim in \texttt{anc/verification.log}:
\begin{itemize}
\item 3 declarations depend only on \texttt{propext};
\item 6 declarations depend only on \texttt{propext, Quot.sound};
\item 26 declarations depend only on \texttt{propext, Classical.choice, Quot.sound}.
\end{itemize}
Table~\ref{tab:axioms} lists all 35 audited declarations and their exact kernel-reported axioms.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (namespace \texttt{BooleanFourier}) & Verified Axioms \\
\midrule
\texttt{length\_allBVec} & \texttt{propext} \\
\texttt{sumBVec\_eq\_listSumInt} & \texttt{propext} \\
\texttt{countBVec\_eq\_filter\_length} & \texttt{propext} \\
\texttt{nodup\_allBVec} & \texttt{propext, Quot.sound} \\
\texttt{chi\_mul\_left} & \texttt{propext, Quot.sound} \\
\texttt{chi\_mul\_right} & \texttt{propext, Quot.sound} \\
\texttt{chi\_flipBit} & \texttt{propext, Quot.sound} \\
\texttt{fourierCoeff\_empty} & \texttt{propext, Quot.sound} \\
\texttt{fourierCoeff\_xor} & \texttt{propext, Quot.sound} \\
\texttt{sum\_chi\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{chi\_orthogonality} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{chi\_dual\_orthogonality} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourier\_inversion} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourier\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{plancherel} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{parseval} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{parseval\_boolean} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{scaledVar\_eq\_centered\_sum\_sq} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{variance\_eq\_nonempty\_fourier} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{variance\_boolean} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourierCoeff\_deriv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourier\_influence\_general} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourier\_influence\_boolean} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{total\_influence\_general} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{total\_influence\_boolean} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{poincare\_inequality\_general} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{poincare\_inequality\_boolean} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{poincare\_eq\_iff\_deg\_le\_1} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{balanced\_total\_influence\_ge\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{boolean\_total\_influence\_le\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fourierCoeff\_bconv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dictator\_infCount} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dictator\_totalInfCount} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{dictator\_poincare\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{parity\_totalInfCount} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 35-declaration Lean~4.37.1 kernel axiom audit of \texttt{BooleanFourier.lean} (verbatim log in \texttt{anc/verification.log}). Totals: 3 declarations with \texttt{propext}, 6 with \texttt{propext, Quot.sound}, and 26 with \texttt{propext, Classical.choice, Quot.sound}.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{BooleanFourier.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}